\documentclass[10pt]{amsart}
\usepackage{mathtools,amssymb}
\usepackage{enumitem,needspace,setspace,etoolbox}
\setlist[enumerate]{font=\normalfont}
\usepackage[a4paper,left=2.8cm,right=2.8cm,top=3cm,bottom=3cm]{geometry}
\usepackage[hidelinks]{hyperref}
\usepackage[capitalise,noabbrev,nosort]{cleveref}
\AddToHook{cmd/subsection/before}{\Needspace{4\baselineskip}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}

\crefname{maintheorem}{Theorem}{Theorems}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\AddToHook{env/proposition/before}{\Needspace{4\baselineskip}}
\AddToHook{env/lemma/before}{\Needspace{4\baselineskip}}
\AddToHook{env/corollary/before}{\Needspace{4\baselineskip}}
\AddToHook{env/maintheorem/before}{\Needspace{4\baselineskip}}
\AddToHook{env/example/before}{\Needspace{4\baselineskip}}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\fix}{fix}
\newcommand{\F}{\mathbb{F}}
\makeatletter
\patchcmd{\abstract}{\leftmargin3pc}{\leftmargin4pc}{}{}
\makeatother
\numberwithin{equation}{section}
\allowdisplaybreaks
\renewcommand{\le}{\leqslant}

\renewcommand{\ge}{\geqslant}

\setlist[enumerate,1]{label=\textup{(\roman*)},ref=\textup{(\roman*)}}
\hypersetup{pdftitle={A character-free proof of the Frobenius-Wielandt theorem},
 pdfkeywords={Frobenius-Wielandt theorem, Frobenius groups, derangements, permutation groups}}
\title[A character-free proof of the Frobenius--Wielandt theorem]{A character-free proof\\ of the Frobenius--Wielandt theorem}
\date{}
\begin{document}
\begin{abstract}
Let $G$ be a finite transitive permutation group in which every nonidentity element fixes
at most one point. By Frobenius' theorem, the identity and the elements without
fixed points form a normal subgroup of~$G$. We give a self-contained and character-free proof of this result
and of the more general Frobenius--Wielandt theorem. The main step is to extend an action
of a point stabiliser on an elementary abelian group of order coprime to $|G|$ to an action
of $G$ in which the elements without fixed points act trivially. We obtain the extended action by counting
$G$-homomorphisms between elementary abelian groups.
\end{abstract}
\maketitle

\section{Introduction}

All groups in the present work are finite, and all actions on abelian groups are by automorphisms. Let $G$ be a group acting on a set $\Omega$. An element of $G$ that fixes no point of $\Omega$ is
called a \emph{derangement}. In 1901 Frobenius proved the following theorem.

\begin{maintheorem}[{Frobenius \cite[Satz~V]{Frobenius1901}}]\label{thm:frobenius}
Let $G$ be a group acting transitively on a set $\Omega$ such that every nonidentity element
of $G$ fixes at most one point. Then the set $K$ consisting of the identity and the derangements in
$G$ is a normal subgroup of $G$.
\end{maintheorem}

If $G$ satisfies the hypothesis of \cref{thm:frobenius} and the stabiliser $H$ of a point is a nontrivial proper
subgroup of $G$, then $G$ is
called a \emph{Frobenius group} and $H$ is called a \emph{Frobenius complement} of $G$.
For a subset $Y$ of a group $G$ and an element $x$ of $G$ we write $Y^x=x^{-1}Yx$. In 1958 Wielandt
generalised Frobenius' theorem in the following way.

\begin{maintheorem}[{Wielandt \cite[Satz~1]{Wielandt1958}}]\label{thm:wielandt}
Let $H$ be a subgroup of a group $G$, and let $M$ be a normal subgroup of $H$ such that
$H\cap H^x\le M$ for every $x\in G\setminus H$. Then there exists a unique normal subgroup $K$
of $G$ such that $G=HK$ and $H\cap K=M$. Moreover,
\[
 K=G\setminus\bigcup_{x\in G}(H\setminus M)^x.
\]
\end{maintheorem}

\cref{thm:wielandt} is known as the \emph{Frobenius--Wielandt theorem}. \cref{thm:frobenius} is the
case in which $H$ is the stabiliser of a point and $M=1$, since the stabilisers of the other points
are the subgroups $H^x$ with $x\in G\setminus H$.

In the present work we give character-free proofs of both theorems. The main step in both proofs is
\cref{prop:extension}, by which certain actions of $H$ on abelian groups extend to actions of
$G$. We deduce \cref{thm:frobenius} from it in \cref{sec:frobenius} and \cref{thm:wielandt} in
\cref{sec:wielandt}.

The proof of Frobenius \cite[pp.~1223--1225]{Frobenius1901} uses characters.
Burnside had already proved \cref{thm:frobenius} without characters for a point stabiliser of even
order \cite[\S 105]{Burnside1897}, and had also proved it for a solvable point stabiliser
\cite[pp.~240--243]{Burnside1900}. Gr\"un \cite[p.~165]{Gruen1945} wrote that
Frobenius' theorem ``steht bisher v\"ollig isoliert da'' (has so far stood entirely alone). By means
of the transfer homomorphism, Gr\"un \cite[pp.~165--168]{Gruen1945} proved that a normal subgroup
$K$ as in \cref{thm:wielandt} exists if $H/M$ is solvable, and conjectured that this is true in
general.  Wielandt's proof of the general case uses characters.

The statements of \cref{thm:frobenius,thm:wielandt} are elementary, and it is natural to ask for
proofs that do not use characters. Huppert \cite[p.~495]{Huppert1967}, Jacobson \cite[p.~320]{Jacobson1980}, Suzuki
\cite[p.~112]{Suzuki1982} and Isaacs \cite[p.~182]{Isaacs2008} wrote that no character-free proof
of \cref{thm:frobenius} was known. Dixon and Mortimer \cite[p.~86]{DixonMortimer1996} described
\cref{thm:frobenius} as an early triumph of character theory and wrote that ``there is still no more
elementary proof known''.
Kurzweil and Stellmacher \cite[p.~80]{KurzweilStellmacher2004} wrote that no purely group-theoretic
proof was known. In 2026 M\"uller \cite[p.~551]{Mueller2026} wrote that there was still no proof
without character theory. There are several results in
this direction. Let $H$ be a nontrivial point stabiliser. Corr\'adi and Horv\'ath \cite[Theorem~2.2]{CorradiHorvath1996}
proved \cref{thm:frobenius} when some element of $H$ whose order is the smallest prime divisor of
$|H|$ generates a solvable subgroup
together with each of its conjugates. Flavell \cite[Theorem~D]{Flavell2000} showed that
any nonidentity element of $H$ with this property suffices. Flavell \cite[Corollary~B]{Flavell2000}
also proved \cref{thm:frobenius} when $G$ is not simple.
Kaplan and Lev \cite[Assertion~1]{KaplanLev2002} showed that for a given Frobenius group it suffices
to prove without characters that for any two distinct points $\alpha$ and $\beta$ there is a
derangement that maps $\alpha$ to $\beta$. Using Fourier analysis on the centre of the complex group
algebra instead of characters, Tao \cite{Tao2013b} proved \cref{thm:frobenius} for all $G$ and
remarked that this proof was ``not all that far from character-based in spirit''.

The subgroup $K$ in \cref{thm:wielandt} is closely related to the subgroup generated by the
derangements in the action of $G$ on the set of right cosets of $H$. Let $J$ be the subgroup of $H$
generated by all intersections $H\cap H^x$ with $x\in G\setminus H$. When $H$ is not normal in $G$, Knapp and Schmid \cite[Theorem~4]{KnappSchmid2009}
proved that $J$ is the intersection of $H$ with the subgroup generated by all derangements, and
Kaplan \cite[Theorem~1.8]{Kaplan2019} proved that $J$ is also the intersection of $H$ with the
subgroup generated by all elements that fix at least two points. Both proofs use characters. Bailey,
Cameron, Gavioli and Scoppola \cite[p.~4]{Bailey2025} remarked that a
character-free proof of these equalities would give a character-free proof of \cref{thm:wielandt}
for $M=J$, and in particular of \cref{thm:frobenius}. We deduce the two equalities from
\cref{thm:wielandt} in \cref{cor:kaplan}.

The idea of our proof of \cref{thm:frobenius} is as follows. Let $G$, $\Omega$ and $K$ be as in \cref{thm:frobenius}, let $H$ be the stabiliser of a point,
and let $H$ act faithfully on an abelian group $U$. Suppose that this action
extends to an action of $G$ on $U$ in which every derangement acts trivially. Then the kernel of the
action of $G$ is a normal subgroup of $G$ that contains every derangement and has trivial
intersection with every conjugate of $H$. This kernel is therefore equal to $K$. To prove \cref{thm:frobenius}, it is enough
to find an action of $G$ on an abelian group in which $H$ acts faithfully and every derangement
acts trivially.

Let $p$ be a prime that does not divide $|G|$. We take $U$ to be an elementary abelian $p$-group. In
\cref{sec:frobenius} we write $U$ as a direct sum of $H$-invariant subgroups on which $H$ acts irreducibly, and
extend the action of $H$ on each summand to an action of $G$. We may therefore assume that $H$ acts irreducibly on
$U$. This action need not be faithful,
but we may assume that it is nontrivial. Let $A$ be the group of all functions $f\colon G\to U$ such that $f(hx)=h(f(x))$ for all $h\in H$ and $x\in G$. The group $G$ acts on $A$ by
$(gf)(x)=f(xg)$. We may regard $\Omega$ as the set of right cosets of $H$, and $G$ acts in the same way
on the group $P$ of all functions from $\Omega$ to $U$. The constant functions form a subgroup $P_0$ of $P$
on which $G$ acts trivially. We prove that $A=C_1\oplus V_1$ and $P=C_2\oplus P_0$ with $G$-invariant subgroups $C_1$, $V_1$
and $C_2$ such that there is an isomorphism from $C_1$ to $C_2$ that commutes with the action of $G$. The map $f\mapsto f(1)$ is then
an isomorphism from $V_1$ to $U$ that commutes with the action of $H$. Every derangement fixes the same number of elements in $A$ and in $P$, and
it follows that every derangement acts trivially on $V_1$. Thus $V_1$ gives the required action of $G$ on $U$.

To prove that $V_1$ exists, we count homomorphisms. Let $G$ act on abelian groups $X$ and $Y$.
Following Gorenstein \cite[p.~75]{Gorenstein1980}, we write $\Hom_G(X,Y)$ for the set of all
homomorphisms $\varphi\colon X\to Y$ such that $\varphi(gx)=g\varphi(x)$ for all $g\in G$ and $x\in X$. We define $\Hom_H(X,Y)$ in the same way.
Let $D$ be the group of all automorphisms of $U$ that lie in $\Hom_H(U,U)$. Since $H$ acts
irreducibly on $U$, every nonzero element of $\Hom_H(U,U)$ is bijective. Therefore
$\lvert\Hom_H(U,U)\rvert=1+|D|$. We shall show
that
\[
 \frac{\lvert\Hom_G(A,A)\rvert\,\lvert\Hom_G(P,P)\rvert}
      {\lvert\Hom_G(A,P)\rvert\,\lvert\Hom_G(P,A)\rvert}=(1+|D|)\,\lvert\Hom_G(P_0,P_0)\rvert.
\]
We choose $G$-invariant subgroups with $A=C_1\oplus V_1$ and $P=C_2\oplus V_2$ such that $\Hom_G(C_1,C_2)$ contains an isomorphism and $|C_1|$ is as large as possible.
For this choice the quotient is equal to $\lvert\Hom_G(V_1,V_1)\rvert\,\lvert\Hom_G(V_2,V_2)\rvert$, and $V_2$ contains $P_0$. No nonidentity element of $D$ fixes a nonzero element of $U$, and we deduce from this that
$\lvert\Hom_G(V_1,V_1)\rvert$ is congruent to $1$ modulo $|D|$. Since $|V_1|=|V_2|$, we have $V_1\ne0$, and therefore $\lvert\Hom_G(V_1,V_1)\rvert\ge1+|D|$. It follows that $V_2=P_0$.

The proofs of \cref{thm:frobenius,thm:wielandt} are self-contained and require only a first course in
group theory and basic linear algebra. No characters, traces or complex numbers occur in them, and in
this sense they are group-theoretic. \cref{lem:maschke,lem:reciprocity,lem:schur} are elementary
forms of Maschke's theorem, Frobenius reciprocity and Schur's lemma. In \cref{sec:remarks} we discuss
the relation of
\cref{prop:extension} to Frobenius' proof and to a remark of Tao \cite[\S 2, Remark~1]{Tao2013a}.

\section{Counting homomorphisms}

Let $p$ be a prime. We write elementary abelian $p$-groups additively and their direct products
as direct sums. Let $L$ be a group that acts on elementary abelian $p$-groups $X$ and
$Y$. A homomorphism $\varphi\colon X\to Y$ is an \emph{$L$-homomorphism} if $\varphi(\ell
x)=\ell\varphi(x)$ for all $\ell\in L$ and $x\in X$. The kernel and the image of an $L$-homomorphism
are $L$-invariant. We write $\Hom_L(X,Y)$ for the set of all $L$-homomorphisms from $X$ to $Y$. If
one of them is bijective, then $X$ and $Y$ are \emph{$L$-isomorphic}, and we write $X\cong_LY$.

We need the following case of Maschke's theorem and prove it for completeness.

\begin{lemma}\label{lem:maschke}
Let $L$ be a group, let $p$ be a prime that does not divide $|L|$, and let $X$ be an
elementary abelian $p$-group on which $L$ acts. Then every $L$-invariant subgroup of $X$ has an
$L$-invariant complement in $X$.
\end{lemma}

\begin{proof}
Let $Y$ be an $L$-invariant subgroup of $X$. We regard $X$ as a vector space over $\F_p$ and choose a linear projection $\pi$ of $X$ onto $Y$.
Since $p$ does not divide $|L|$, we can define
\[
 \rho=\frac{1}{|L|}\sum_{\ell\in L}\ell\pi\ell^{-1}.
\]
Every map $\ell\pi\ell^{-1}$ sends $X$ into $Y$ and fixes every element of $Y$.
Therefore $\rho$ is a projection of $X$ onto $Y$. It commutes with the action of $L$ because conjugation by an element of $L$ permutes the summands. Hence the kernel of $\rho$ is
an $L$-invariant complement of $Y$ in $X$.
\end{proof}

\begin{lemma}\label{lem:additivity}
Let $L$ be a group, let $p$ be a prime, and let $X$ and $Y$ be elementary abelian
$p$-groups on which $L$ acts. If $X=X_1\oplus X_2$ and $Y=Y_1\oplus Y_2$ with $L$-invariant
subgroups $X_1$, $X_2$, $Y_1$ and $Y_2$, then
\[
 \lvert\Hom_L(X,Y)\rvert=\lvert\Hom_L(X_1,Y)\rvert\,\lvert\Hom_L(X_2,Y)\rvert
 =\lvert\Hom_L(X,Y_1)\rvert\,\lvert\Hom_L(X,Y_2)\rvert.
\]
\end{lemma}

\begin{proof}
An $L$-homomorphism from $X_1\oplus X_2$ to $Y$ is determined by its restrictions to $X_1$ and
$X_2$, and these can be chosen arbitrarily in $\Hom_L(X_1,Y)$ and $\Hom_L(X_2,Y)$. An
$L$-homomorphism from $X$ to $Y_1\oplus Y_2$ is determined by its two components, and these can be
chosen arbitrarily in $\Hom_L(X,Y_1)$ and $\Hom_L(X,Y_2)$.
\end{proof}

In \cref{sec:frobenius} we shall apply the next lemma with $L=G$ to the groups $A$ and $P$ of the introduction.

\begin{lemma}\label{lem:common}
Let $L$ be a group, let $p$ be a prime that does not divide $|L|$, and let $A$ and $P$ be elementary abelian $p$-groups
on which $L$ acts. Then $A=C_1\oplus V_1$ and $P=C_2\oplus V_2$ with $L$-invariant subgroups $C_1$, $V_1$, $C_2$ and $V_2$ such that
$C_1\cong_L C_2$ and $\lvert\Hom_L(V_1,V_2)\rvert=\lvert\Hom_L(V_2,V_1)\rvert=1$. Moreover,
\begin{equation}\label{eq:cancel}
 \frac{\lvert\Hom_L(A,A)\rvert\,\lvert\Hom_L(P,P)\rvert}
      {\lvert\Hom_L(A,P)\rvert\,\lvert\Hom_L(P,A)\rvert}
 =\lvert\Hom_L(V_1,V_1)\rvert\,\lvert\Hom_L(V_2,V_2)\rvert.
\end{equation}
\end{lemma}

\begin{proof}
Let $C_1$ be an $L$-invariant subgroup of $A$ of largest order such that $C_1\cong_L C_2$ for some
$L$-invariant subgroup $C_2$ of $P$. By \cref{lem:maschke}, we have $A=C_1\oplus V_1$ and $P=C_2\oplus
V_2$ with $L$-invariant subgroups $V_1$ and $V_2$. If $Z_1$ and $Z_2$ are $L$-invariant subgroups of
$V_1$ and $V_2$ such that $Z_1\cong_L Z_2$, then $C_1\oplus Z_1\cong_L C_2\oplus Z_2$, and $Z_1=0$ by the choice
of $C_1$. Now let $\varphi$ be an $L$-homomorphism from $V_1$ to $V_2$ or from $V_2$ to $V_1$. By
\cref{lem:maschke}, the kernel of $\varphi$ has an $L$-invariant complement, and this complement is
$L$-isomorphic to the image of $\varphi$. Therefore the image of $\varphi$ is $0$, and $\varphi=0$.

By \cref{lem:additivity}, the number $\lvert\Hom_L(A,P)\rvert$ is the product of
$\lvert\Hom_L(C_1,C_2)\rvert$, $\lvert\Hom_L(C_1,V_2)\rvert$, $\lvert\Hom_L(V_1,C_2)\rvert$ and
$\lvert\Hom_L(V_1,V_2)\rvert$. The other three numbers in \eqref{eq:cancel} are products of the
same form. Since $C_1\cong_L C_2$, all factors that involve $C_1$ or $C_2$ cancel. The other two factors in
the denominator are $\lvert\Hom_L(V_1,V_2)\rvert$ and $\lvert\Hom_L(V_2,V_1)\rvert$, and both are equal to $1$.
\end{proof}

Let $H$ be a subgroup of a group $G$, and let $Y$ be an
elementary abelian $p$-group on which $H$ acts. We write $\Ind_H^G(Y)$ for the group of all
functions $f\colon G\to Y$ such that
\[
 f(hx)=h(f(x))\qquad(h\in H,\ x\in G).
\]
The group $G$ acts on $\Ind_H^G(Y)$ by $(gf)(x)=f(xg)$. A function in $\Ind_H^G(Y)$ is
determined by its values at representatives of the right cosets of $H$, and these values can be
chosen arbitrarily. Thus $|\Ind_H^G(Y)|=|Y|^{|G:H|}$. The map $f\mapsto f(1)$ from $\Ind_H^G(Y)$ to $Y$ is an $H$-homomorphism, since
$(hf)(1)=f(h)=h(f(1))$ for all $h\in H$. In \cref{sec:frobenius} the groups $A$ and $P$ have the form $\Ind_H^G(Y)$, and we use the next lemma to compute the left side of \eqref{eq:cancel}.

\begin{lemma}\label{lem:reciprocity}
Let $H$ be a subgroup of a group $G$, let $p$ be a prime, and let $X$ and $Y$ be
elementary abelian $p$-groups such that $G$ acts on $X$ and $H$ acts on $Y$. Then
$\lvert\Hom_G(X,\Ind_H^G(Y))\rvert=\lvert\Hom_H(X,Y)\rvert$.
\end{lemma}

\begin{proof}
Let $\varphi\in\Hom_G(X,\Ind_H^G(Y))$. The map $\varphi_1\colon X\to Y$ with $\varphi_1(x)=\varphi(x)(1)$ lies in $\Hom_H(X,Y)$ because the map $f\mapsto f(1)$ is an $H$-homomorphism.
Moreover, $\varphi$ is determined by $\varphi_1$, since $\varphi(x)(g)=(g\varphi(x))(1)=\varphi(gx)(1)=\varphi_1(gx)$ for all $x\in X$ and $g\in G$.

Conversely, let $\psi\in\Hom_H(X,Y)$, and for $x\in X$ let $\varphi(x)$ be the function on $G$ with $\varphi(x)(g)=\psi(gx)$. For all
$g,g_0\in G$ and $h\in H$ we have
\[
 \varphi(x)(hg)=\psi(hgx)=h\bigl(\varphi(x)(g)\bigr)\quad\text{and}\quad
 \varphi(g_0x)(g)=\psi(gg_0x)=\varphi(x)(gg_0)=(g_0\varphi(x))(g).
\]
It follows that $\varphi\in\Hom_G(X,\Ind_H^G(Y))$ and $\varphi_1=\psi$. The map
$\varphi\mapsto\varphi_1$ is therefore bijective.
\end{proof}

\section{Proof of Frobenius' theorem}\label{sec:frobenius}

Let $H$ be a subgroup of a group $G$. The group $G$ acts by right multiplication on the set
$\Omega$ of right cosets of $H$, and the stabiliser of the coset $Hx$ is $H^x$. An element of $G$
is therefore a derangement on $\Omega$ if and only if it lies in no conjugate of $H$. The main step in
the proofs of \cref{thm:frobenius,thm:wielandt} is the following proposition.

\begin{proposition}\label{prop:extension}
Let $H$ be a subgroup of a group $G$, let $\Omega$ be the set of right cosets of $H$, let $p$
be a prime that does not divide $|G|$, and let $U$ be an elementary abelian $p$-group on which
$H$ acts. Suppose that $H\cap H^x$ acts trivially on $U$ for every $x\in G\setminus H$. Then the
action of $H$ on $U$ extends to an action of $G$ on $U$ such that every derangement on $\Omega$ acts
trivially.
\end{proposition}

We first deduce Frobenius' theorem from \cref{prop:extension}.

\begin{proof}[Proof of \cref{thm:frobenius}]
Let $H$ be the stabiliser of a point. Since $G$ acts transitively on $\Omega$, we may assume that
$\Omega$ is the set of right cosets of $H$. If $x\in G\setminus H$, then every element of $H\cap H^x$
fixes the two points $H$ and $Hx$, and therefore $H\cap H^x=1$. Let $p$ be a prime that does not divide $|G|$, and
let $U$ be the group of all functions from $H$ to $\F_p$. This is an
elementary abelian $p$-group, and $H$ acts on it by $(hu)(y)=u(yh)$. By \cref{prop:extension},
this action extends to an action of $G$ on $U$ such that every derangement acts trivially. The
kernel of the action of $G$ on $U$ is a normal subgroup of $G$ and contains every derangement.

Let $u\in U$ be the function with $u(1)=1$ and $u(y)=0$ for $y\ne1$. If $h$ is a nonidentity element
of $H$, then $(hu)(1)=u(h)=0$ and $hu\ne u$. Thus no nonidentity element of $H$ lies in the
kernel. Since the kernel is normal, it contains no nonidentity element of a conjugate of $H$. Every
nonidentity element of the kernel is then a derangement, and the kernel is equal to $K$.
\end{proof}

In the rest of this section we prove \cref{prop:extension}. Let $G$, $H$, $\Omega$, $p$ and $U$ be as in this proposition. By \cref{lem:maschke}
and induction on $|U|$, the group $U$ is a direct sum of $H$-invariant
subgroups on which $H$ acts irreducibly. It is enough to prove \cref{prop:extension} for each of
these subgroups. If $H$ acts trivially on $U$, then the trivial action of $G$ on $U$ has the
required properties. We therefore assume in the rest of this section that $H$ acts irreducibly and nontrivially on $U$.

Let $D$ be the group of all automorphisms of $U$ that lie in $\Hom_H(U,U)$, and let $T$ be the
group $U$ with the trivial action of $G$. Let $A=\Ind_H^G(U)$ and $P=\Ind_H^G(T)$. The elements of $P$ are the functions from $G$ to $T$ that are constant
on every right coset of $H$, and we regard them as functions on $\Omega$. Let $P_0$ be the subgroup of all constant functions in $P$. Then $P_0\cong_GT$.

\begin{lemma}\label{lem:schur}
We have $\lvert\Hom_H(U,U)\rvert=1+|D|$ and $\lvert\Hom_H(U,T)\rvert=\lvert\Hom_H(T,U)\rvert=1$.
Moreover, no nonidentity element of $D$ fixes a nonzero element of $U$.
\end{lemma}

\begin{proof}
Since $H$ acts irreducibly on $U$, every nonzero $H$-homomorphism from $U$ to $U$ or to $T$ has
kernel $0$, and it is bijective because $|U|=|T|$. The nonzero $H$-homomorphisms from $U$ to $U$ are
therefore the elements of $D$. There is no bijective $H$-homomorphism from $U$ to $T$, because $H$
acts trivially on $T$ and nontrivially on $U$.

The elements of $U$ fixed by $H$ form an $H$-invariant subgroup. It is not equal to $U$ because $H$ acts nontrivially, and it is $0$ because $H$ acts irreducibly.
Since $H$ fixes every element of the image of an $H$-homomorphism from $T$ to $U$, this image is $0$. If $\delta$ is a nonidentity element of $D$, then the map $u\mapsto\delta(u)-u$ is a nonzero
$H$-homomorphism from $U$ to $U$. Its kernel is $0$, and $\delta$ fixes no nonzero element of $U$.
\end{proof}

For a subset $\Delta$ of $\Omega$ let $A(\Delta)$ and $P(\Delta)$ be the groups of all functions in
$A=\Ind_H^G(U)$ and in $P=\Ind_H^G(T)$ that vanish on every coset outside $\Delta$. In the next lemma we consider
the action of a subgroup $L$ of $G$ on these groups. We shall apply this lemma in the proof of \cref{lem:decompositions} with $L=H$ and with $L$ generated by a derangement.
For $x\in G$ the group $H\cap L^x$ consists of the elements $x^{-1}\ell x$ such
that $\ell\in L$ fixes~$Hx^{-1}$.

\begin{lemma}\label{lem:restriction}
Let $L$ be a subgroup of $G$, and let $\Delta$ be an $L$-invariant subset of
$\Omega$. Suppose that $H\cap L^x$ acts trivially on $U$ for every
$x\in G$ with $Hx^{-1}\in\Delta$. Then $A(\Delta)\cong_LP(\Delta)$.
\end{lemma}

\begin{proof}
Since $\Delta$ is $L$-invariant, so are the groups $A(\Delta)$ and $P(\Delta)$. Let $Hx_1,\dots,Hx_r$
be representatives of the orbits of $L$ on $\Delta$, and let $f\in A(\Delta)$. If $Hx_i\ell=Hx_i\ell'$ with $\ell,\ell'\in L$, then
$x_i\ell'=hx_i\ell$ for some $h\in H\cap L^{x_i^{-1}}$, and $f(x_i\ell')=h(f(x_i\ell))=f(x_i\ell)$. We can therefore define a function
$\bar f\in P(\Delta)$ by
\[
 \bar f(Hx_i\ell)=f(x_i\ell)\qquad(\ell\in L,\ 1\le i\le r).
\]
If $\ell_0\in L$, then $\overline{\ell_0f}(Hx_i\ell)=(\ell_0f)(x_i\ell)=f(x_i\ell\ell_0)=\bar f(Hx_i\ell\ell_0)=(\ell_0\bar f)(Hx_i\ell)$. Since the map $f\mapsto\bar f$ is also additive, it is an
$L$-homomorphism from $A(\Delta)$ to $P(\Delta)$. It is injective because $f$ is determined by its values at the elements $x_i\ell$, and both groups have order
$|U|^{|\Delta|}$. Hence it is bijective.
\end{proof}

\begin{lemma}\label{lem:decompositions}
Let $\Delta$ be the set of all right cosets of $H$ other than $H$. Then $A\cong_HU\oplus P(\Delta)$ and $P\cong_HT\oplus P(\Delta)$. Moreover, if $k$ is a derangement on $\Omega$,
then $A\cong_{\langle k\rangle}P$.
\end{lemma}

\begin{proof}
The functions in $A$ that vanish on every coset in $\Delta$ form a complement of $A(\Delta)$ in $A$.
Both groups are $H$-invariant because $H$ fixes the coset $H$. The map $f\mapsto f(1)$ from this complement to $U$ is a bijective $H$-homomorphism, and we obtain $A\cong_HU\oplus
A(\Delta)$. In the same way we obtain $P\cong_HT\oplus P(\Delta)$. If $Hx^{-1}\in\Delta$, then $x\in
G\setminus H$, and $H\cap H^x$ acts trivially on $U$. Hence $A(\Delta)\cong_HP(\Delta)$ by
\cref{lem:restriction} with $L=H$.

Let $k$ be a derangement on $\Omega$, and let $x\in G$. The
element $y=x^{-1}kx$ is also a derangement and does not lie in $H$. Every element of $\langle y\rangle$ commutes with $y$, and it follows that
$H\cap\langle k\rangle^x=H\cap\langle y\rangle\le H\cap H^y$. Since $H\cap H^y$ acts trivially on $U$, we obtain $A\cong_{\langle
k\rangle}P$ by \cref{lem:restriction} with $L=\langle k\rangle$ and with $\Omega$ in place of $\Delta$.
\end{proof}

\begin{proof}[Proof of \cref{prop:extension}]
Let $A=C_1\oplus V_1$ and $P=C_2\oplus V_2$ be the decompositions of \cref{lem:common} with $L=G$. By \cref{lem:reciprocity}, the left side of \eqref{eq:cancel} is equal to
\[
 \frac{\lvert\Hom_H(A,U)\rvert\,\lvert\Hom_H(P,T)\rvert}
      {\lvert\Hom_H(A,T)\rvert\,\lvert\Hom_H(P,U)\rvert}
 =\frac{\lvert\Hom_H(U,U)\rvert\,\lvert\Hom_H(T,T)\rvert}
      {\lvert\Hom_H(U,T)\rvert\,\lvert\Hom_H(T,U)\rvert}.
\]
The two quotients are equal by \cref{lem:additivity,lem:decompositions} because the factors that involve $P(\Delta)$ cancel. Moreover, $G$ acts trivially on $T$, and therefore $\Hom_H(T,T)=\Hom_G(T,T)$. It now follows from \cref{lem:common,lem:schur} that
\begin{equation}\label{eq:four}
 \lvert\Hom_G(V_1,V_1)\rvert\,\lvert\Hom_G(V_2,V_2)\rvert=(1+|D|)\,\lvert\Hom_G(T,T)\rvert.
\end{equation}

We first show that $P_0\le V_2$. By \cref{lem:reciprocity,lem:schur}, we have
$\lvert\Hom_G(T,A)\rvert=\lvert\Hom_H(T,U)\rvert=1$. Since $P_0\cong_GT$ and $C_2$ is $G$-isomorphic to a subgroup of $A$, the projection from $P$ to $C_2$ with kernel $V_2$ is $0$ on $P_0$, and
therefore $P_0\le V_2$. By \cref{lem:maschke}, we have $V_2=P_0\oplus Z$ for some $G$-invariant subgroup $Z$, and it follows from \cref{lem:additivity} that
\begin{equation}\label{eq:lower}
 \lvert\Hom_G(V_2,V_2)\rvert\ge\lvert\Hom_G(T,T)\rvert\,\lvert\Hom_G(Z,Z)\rvert.
\end{equation}

We now show that $\lvert\Hom_G(V_1,V_1)\rvert\ge1+|D|$. Since $\lvert\Hom_G(V_1,V_2)\rvert=1$ and $C_1\cong_G C_2$, it follows from \cref{lem:additivity,lem:reciprocity} that
\begin{align*}
 \lvert\Hom_H(V_1,U)\rvert=\lvert\Hom_G(V_1,A)\rvert&=\lvert\Hom_G(V_1,C_2)\rvert\,\lvert\Hom_G(V_1,V_1)\rvert\\
 &=\lvert\Hom_G(V_1,P)\rvert\,\lvert\Hom_G(V_1,V_1)\rvert=\lvert\Hom_H(V_1,T)\rvert\,\lvert\Hom_G(V_1,V_1)\rvert.
\end{align*}
The group $D$ acts on $\Hom_H(V_1,U)$ and on
$\Hom_H(V_1,T)$ by $(\delta\varphi)(v)=\delta(\varphi(v))$. If $\delta\varphi=\varphi$ for some $\delta\ne1$, then $\delta$ fixes every element of $\varphi(V_1)$, and $\varphi=0$ by
\cref{lem:schur}. Hence all orbits of $D$ on the nonzero elements of these two groups have length $|D|$. The orders of both groups are therefore congruent to $1$ modulo $|D|$, and we obtain
\begin{equation}\label{eq:congruence}
 \lvert\Hom_G(V_1,V_1)\rvert\equiv1\pmod{|D|}.
\end{equation}
Since $|A|=|P|$ and
$|C_1|=|C_2|$, we have $|V_1|=|V_2|\ge|P_0|=|U|>1$. Thus the zero map and the identity are distinct elements of $\Hom_G(V_1,V_1)$, and $\lvert\Hom_G(V_1,V_1)\rvert\ge1+|D|$ by \eqref{eq:congruence}.

By \eqref{eq:four}, \eqref{eq:lower} and this inequality, we have $\lvert\Hom_G(Z,Z)\rvert=1$. Hence $Z=0$ and $V_2=P_0$, and it follows that
\begin{equation}\label{eq:direct-sum}
 A=C_1\oplus V_1,\qquad P=C_2\oplus P_0,\qquad C_1\cong_G C_2\qquad\text{and}\qquad|V_1|=|U|.
\end{equation}

The map $\varepsilon\colon V_1\to U$ with $\varepsilon(f)=f(1)$ is an $H$-homomorphism. If $f$ is a nonzero element of $V_1$, then
$f(g)\ne0$ for some $g\in G$, and $\varepsilon(gf)=f(g)\ne0$. Thus $\varepsilon(V_1)$ is a nonzero $H$-invariant subgroup of $U$. It is equal to $U$ because $H$ acts irreducibly, and
$\varepsilon$ is bijective because $|V_1|=|U|$. For $g\in G$ and $u\in U$ we
define $gu=\varepsilon(g\varepsilon^{-1}(u))$. This is an action of $G$ on $U$, and it extends the action of
$H$ because $\varepsilon$ is an $H$-homomorphism.

Let $k$ be a derangement on $\Omega$. By \eqref{eq:direct-sum} and \cref{lem:decompositions}, we have
$C_1\oplus V_1\cong_{\langle k\rangle}C_2\oplus P_0$. The number of elements fixed by $k$ in one of these direct sums is the product of the numbers of fixed elements in the two summands. Since $C_1\cong_G C_2$, it follows that $k$ fixes the same number of elements in
$V_1$ and in $P_0$. This number is $|P_0|=|V_1|$ because $k$ acts trivially on $P_0$. Hence $k$ acts trivially on $V_1$ and on $U$.
\end{proof}

\begin{example}
The congruence \eqref{eq:congruence} is needed in the proof of \cref{prop:extension}. Let $G$ be the group of all permutations
$x\mapsto ax+b$ of the set $\F_7$ with $a\in\{1,2,4\}$, and let $H$ be the stabiliser of $0$, which is
generated by $h\colon x\mapsto2x$. Let $p=2$, and let $U$ be an elementary abelian group of
order~$4$ on which $h$ permutes the three nonzero elements cyclically. Then $H$ acts irreducibly and nontrivially on $U$, and we have $H\cap H^x=1$ for every $x\in G\setminus H$. An
automorphism of $U$ that commutes with $h$ is determined by the image of one nonzero element. Hence $D$ consists of the three automorphisms induced by the elements of $H$, and $|D|=3$. Let $V_1$ and $Z$ be as in the proof of \cref{prop:extension}. By \eqref{eq:four} and
\eqref{eq:lower}, we have $\lvert\Hom_G(V_1,V_1)\rvert\,\lvert\Hom_G(Z,Z)\rvert\le4$. If $Z\ne0$, then both factors are at least $2$ because the zero map and the
identity are distinct. These bounds alone do not exclude $Z\ne0$. However, $\lvert\Hom_G(V_1,V_1)\rvert\ge4$ by \eqref{eq:congruence}, and therefore $Z=0$.
\end{example}

\section{The Frobenius--Wielandt theorem}\label{sec:wielandt}

To prove \cref{thm:wielandt}, we replace the group of functions on $H$ in the proof of
\cref{thm:frobenius} by the group of functions on $H/M$.

\begin{proof}[Proof of \cref{thm:wielandt}]
Let $\Omega$ be the set of right cosets of $H$, let $p$ be a prime that does not divide $|G|$, and let
$U$ be the group of all functions from $H/M$ to $\F_p$. The group $H$ acts on $U$ by
$(hu)(My)=u(Myh)$. Since $M$ is normal in $H$, it acts trivially on $H/M$ and therefore on $U$. By hypothesis, $H\cap H^x\le M$ for every $x\in G\setminus H$, and these intersections also act trivially on $U$. By \cref{prop:extension}, the
action of $H$ on $U$ extends to an action of $G$ on $U$ such that every derangement on $\Omega$ acts
trivially. Let $K$ be the kernel of the action of $G$ on $U$. Then $K$ is a normal subgroup of $G$
and contains every derangement.

An element of $H\setminus M$ does not fix the function that has the value $1$ at $M$ and $0$
elsewhere. Hence $H\cap K=M$, and $H^x\cap K=(H\cap K)^x=M^x$ for every $x\in G$. In
particular, $K$ contains no element of the sets $(H\setminus M)^x$. Conversely, an element of
$G$ that lies in none of these sets is a derangement or lies in $M^x$ for some $x\in G$, and in
both cases it lies in $K$. Therefore $K=G\setminus\bigcup_{x\in G}(H\setminus M)^x$.

Since $M$ is normal in $H$, the set $(H\setminus M)^x$ depends only on the coset $Hx$. The union of these sets
therefore has at most $|G:H|(|H|-|M|)$ elements, and $|K|\ge{|G:H|}|M|$. It follows that $|HK|=|H||K|/|H\cap K|\ge|G|$, and $G=HK$.

It remains to prove that $K$ is unique. Let $K_0$ be a normal subgroup of $G$ such that $G=HK_0$ and
$H\cap K_0=M$. Then $H^x\cap K_0=M^x$ for every $x\in G$, and $K_0$ contains no element of
the sets $(H\setminus M)^x$. It follows that $K_0\le K$. Since $|K_0|=|G||M|/|H|=|K|$, we have
$K_0=K$.
\end{proof}

We now deduce from \cref{thm:wielandt} the two equalities that were mentioned in the introduction.
For $1<H<G$ they are stated together in \cite[Corollary~2.5(b)]{Bailey2025}.

\begin{corollary}\label{cor:kaplan}
Let $H$ be a subgroup of a group $G$, let $\Omega$ be the set of right cosets of $H$, and let
$J$ be the subgroup of $H$ generated by all intersections $H\cap H^x$ with $x\in G\setminus H$. Let $N$
be the subgroup of $G$ generated by all derangements on $\Omega$, and let $W$ be the subgroup of $G$
generated by all elements that fix at least two points of $\Omega$. Then $J=H\cap N=H\cap W$.
\end{corollary}

\begin{proof}
If $h\in H$ and $x\in G\setminus H$, then $(H\cap H^x)^h=H\cap H^{xh}$ and $xh\notin H$. Hence $J$ is normal in $H$, and \cref{thm:wielandt} applies to $M=J$. Let $K$ be the
corresponding normal subgroup of $G$. It contains every derangement, and therefore $H\cap N\le H\cap
K=J$. If $x\in G\setminus H$, then every element of $H\cap H^x$ fixes the two points $H$ and
$Hx$. It follows that $J\le H\cap W$.

It remains to prove that $W\le N$. We use an argument of Zantema \cite[Lemma~6.3]{Zantema1982}. Let
$\fix(g)$ be the number of points of $\Omega$ fixed by $g\in G$, and let $r$ be the number of orbits of
$N$ on $\Omega$. Since $G$ is transitive on $\Omega$, we have $\sum_{g\in
G}\fix(g)=|G|$ and $\sum_{g\in N}\fix(g)=r|N|$
by the orbit-counting lemma (i.e.\ the Cauchy--Frobenius lemma \cite[Theorem~1.7A]{DixonMortimer1996}). Every element outside $N$ fixes at least one point,
and therefore
\[
 |G|-r|N|=\sum_{g\in G\setminus N}\fix(g)\ge|G|-|N|.
\]
It follows that $r=1$ and that every element outside $N$ fixes exactly one point. Hence $W\le N$,
and we obtain $J\le H\cap W\le H\cap N\le J$.
\end{proof}

\section{Remarks}\label{sec:remarks}

In this section we assume some familiarity with representations of finite groups.
Let $G$, $H$, $\Omega$, $p$ and $U$ be as in \cref{prop:extension}, and suppose that $H$ acts irreducibly and nontrivially on $U$.
We use the notation of \cref{sec:frobenius} and write $|U|=p^d$. Then $A$ is the
$\F_pG$-module induced from $U$, and $P$ is the direct sum of $d$ copies of the permutation module
of $G$ on $\Omega$. \cref{lem:restriction} follows from Mackey's formula. If $G$ satisfies the
hypothesis of \cref{thm:frobenius} and $H$ is the stabiliser of a point, then every irreducible
character of $H$ extends to a character of $G$ whose kernel contains every derangement. This was
proved by Frobenius \cite[p.~1225]{Frobenius1901}, and \cref{thm:frobenius} can be deduced from
it in the same way as in \cref{sec:frobenius} (see \cite[Exercise~7.3]{Serre1977}).
\cref{prop:extension} is an analogue for representations over $\F_p$.

Tao \cite[\S 2, Remark~1]{Tao2013a} considered this extension for an irreducible complex
representation of $H$ of degree $m$. In the induced representation of $G$ the extension is the
orthogonal complement of $m$ copies of the space of functions on $\Omega$ with sum $0$. In Tao's
words, it is ``not obvious to me how one would demonstrate (other than via an inspection of
characters)'' that the induced representation contains a copy of this space. Over $\F_p$ the analogous statement for all $d$ copies follows from \eqref{eq:direct-sum}, which we have
proved without characters. Let $B$ be the group of all functions in $P$ whose values on $\Omega$ have sum $0$. It is the direct sum of $d$ copies of the space of functions from $\Omega$ to $\F_p$ with sum $0$. Since $p$ does not divide $|\Omega|$, we have
$P=B\oplus P_0$. Hence $B\cong_GP/P_0\cong_G C_2\cong_G C_1$, and $A$ contains a copy of $B$.

Equation \eqref{eq:four} is related to a sum of squares in Frobenius' proof. Let
$X_1,\dots,X_s$ be representatives of the isomorphism classes of simple $\F_pG$-modules, let $a_i$
and $b_i$ be the multiplicities of $X_i$ in $A$ and in $P$, and let $e_i$ be the dimension of
$\Hom_G(X_i,X_i)$ over $\F_p$. By \cref{lem:maschke,lem:additivity} and Schur's lemma, we have
$\lvert\Hom_G(A,P)\rvert=p^{\sum_ie_ia_ib_i}$, and there are similar formulas for the other three
numbers in \eqref{eq:cancel}. Let $e$ be the dimension of $\Hom_H(U,U)$ over $\F_p$. It follows from \eqref{eq:cancel} and \eqref{eq:four} that $\sum_ie_i(a_i-b_i)^2=e+d^2$.
The trivial module has multiplicity $0$ in $A$ and $d$ in $P$, and therefore the sum over the nontrivial simple modules is $e$. By Schur's lemma, $\Hom_H(U,U)$ is a division ring with multiplicative group
$D$. For every finite $\F_pG$-module $X$ the groups $\Hom_H(X,U)$ and $\Hom_H(X,T)$ are vector spaces over this division ring. Their orders are therefore powers of $1+|D|$, and this explains the congruence \eqref{eq:congruence}.

Now let $G$ be a Frobenius group with Frobenius complement $H$. For a nontrivial irreducible
character of $H$ of degree $m$, Frobenius \cite[pp.~1224--1225]{Frobenius1901} computed the
corresponding sum over the nontrivial irreducible characters of $G$. Its terms are the squares of
the differences between the multiplicities in the induced character and in $m$ times the permutation
character of $G$ on the set of right cosets of $H$. This sum is $1$. Hence one of the differences is $\pm1$ and the others
are $0$. The nonzero difference is $1$ because the induced character and $m$ times the permutation character have the same degree and contain the trivial character with multiplicities $0$ and $m$.
The same sum follows from the computation in the proof of \cref{prop:extension}. Let $U$ now be a complex representation of $H$ with the given character, and define $A$ and $P$ as in \cref{sec:frobenius}.
For complex representations $X$ and $Y$ of $G$ we write $\Hom_{\mathbb{C}G}(X,Y)$ for the space of all complex linear maps $\varphi\colon X\to Y$ such that $\varphi(gx)=g\varphi(x)$ for all $g\in G$ and $x\in X$. Then
\[
 \dim\Hom_{\mathbb{C}G}(A,A)+\dim\Hom_{\mathbb{C}G}(P,P)-\dim\Hom_{\mathbb{C}G}(A,P)-\dim\Hom_{\mathbb{C}G}(P,A)=1+m^2.
\]
The left side is the sum of the squares of the differences for all irreducible characters of $G$, and the trivial character contributes $m^2$.

\Needspace{9\baselineskip}

\end{document}